\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Decoupling with weights: short proofs of refined decoupling and of the fractal L2 estimate of Du and Zhang},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\TT}{\mathbb T}
\newcommand{\eps}{\varepsilon}
\newcommand{\vphi}{\varphi}
\newcommand{\cB}{\mathcal B}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\ang}[1]{\langle#1\rangle}

\title{Decoupling with weights: short proofs of refined decoupling\\ and of the fractal \(L^2\) estimate of Du and Zhang}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 31 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let \(S\) be a hypersurface with positive curvature, a nondegenerate curve, or a cone over such a hypersurface. Let \(f=\sum_\theta f_\theta\), where the Fourier transform of \(f_\theta\) is supported in the box that belongs to a cap \(\theta\) of \(S\) with the side length \(\delta\), and let \(p>2\) be at most the critical exponent of \(\ell^2\) decoupling. We prove
\[
\int|f|^p\Bigl(\sum_\theta g_\theta\Bigr)^{1-\frac p2}dz\le C_\eps\,\delta^{-\eps}\sum_\theta\int|f_\theta|^p\,g_\theta^{1-\frac p2}\,dz
\]
for all positive functions \(g_\theta\) that are nearly constant on the translates of the dual box of \(\theta\). For constant \(g_\theta\) this is the decoupling theorem of Bourgain and Demeter, for curves of Bourgain, Demeter and Guth. If \(g_\theta\) counts wave packets, it is the refined decoupling theorem of Guth, Iosevich, Ou and Wang, with the number of tubes at every single point. For the paraboloid and wave packets with arbitrary weights it was found by OpenAI. Our proof takes one page. It uses decoupling for caps of a fixed size, H\"older's inequality and an affine map, and no function is divided into parts of nearly constant size. We derive a Strichartz inequality with local masses, also on tori, and the weighted \(L^2\) estimates of Carbery, Iliopoulou and Wang. With a second inequality that reproduces itself under a change of scale we estimate \(\int|e^{it\Delta}f|^2H\,dx\,dt\) for arbitrary weights \(0\le H\le1\) by the integrals of \(H\) over tubes. This contains the fractal \(L^2\) estimates of Du and Zhang and of Kim for the paraboloid, and there are weights for which it is stronger.
\end{abstract}

\section{Introduction}

Decoupling inequalities estimate a function \(f\) whose Fourier transform is supported near a curved surface by its parts \(f_\theta\) that belong to small caps \(\theta\) of the surface. In many problems, for example on distance sets, on projections of sets and on the convergence of solutions of the Schr\"odinger equation to their initial values, one needs \emph{refined decoupling}. This is a better inequality on the set of those points that belong to few of the tubes along which the parts of \(f\) travel. In the known proofs \(f\) is divided into wave packets, and the packets, the tubes and the points are divided into classes in which all sizes and numbers are nearly equal. We show that refined decoupling is a special case of an inequality with weights which needs no such division and which follows from ordinary decoupling in one page. For the paraboloid and wave packets with arbitrary weights this inequality is due to OpenAI \cite[Proposition~2.6]{OAI26}, who derived it from refined decoupling, again with a division into classes. We add a direct proof, the inequality for curves and cones (Theorem~\ref{thm:main}), a Strichartz inequality with local masses (Corollary~\ref{cor:strichartz}) and an estimate of \(\int|e^{it\Delta}f|^2H\,dx\,dt\) by the integrals of \(H\) over tubes (Theorem~\ref{thm:tubes}). The other results are known, at least in the main cases, and we give short proofs of them.

\subsection{Weights on the dual boxes}

Let \(\vphi\) be a real function of class \(C^2\) on \([0,1]^n\) whose matrix \(\vphi''\) of second derivatives is positive definite at every point, for example \(\vphi(\xi)=|\xi|^2\), and let \(S\subset\RR^{n+1}\) be its graph. For \(\delta=2^{-j}\), \(j\ge0\), we divide \([0,1]^n\) into cubes with the side length \(\delta\). To each cube belongs a cap \(\theta\) of \(S\). Let \(v\) be the corner of the cube with the smallest coordinates, and
\begin{equation}\label{eq:norm}
|z|_\theta=\delta\,|x+t\vphi'(v)|+\delta^2|t|\qquad\bigl(z=(x,t)\in\RR^n\times\RR\bigr) .
\end{equation}
Up to constants the set \(|z|_\theta\le1\) is a tube with the centre \(0\), the radius \(\delta^{-1}\) and the length \(\delta^{-2}\), and its axis is normal to \(S\) at the point \((v,\vphi(v))\). We say that a function on \(\RR^{n+1}\) has its \emph{spectrum in} \(\theta\) if its Fourier transform vanishes outside of the set of all points
\begin{equation}\label{eq:box}
\bigl(v+\delta\xi,\;\vphi(v)+\delta\ang{\vphi'(v),\xi}+\delta^2\tau\bigr)\qquad\text{with }|\xi|\le C_0,\ |\tau|\le C_0 .
\end{equation}
Here \(C_0\) is a fixed number. The box \eqref{eq:box} and the tube \(|z|_\theta\le1\) are dual to each other, and for large \(C_0\) the box contains the part of \(S\) over the cube.

There are similar definitions for a curve \(\gamma\) in \(\RR^d\) and for the cone over \(S\) in \(\RR^{n+2}\). For the curve
\begin{equation}\label{eq:curvenorm}
|z|_\theta=\sum_{i=1}^d\delta^i\,|\ang{z,\gamma^{(i)}(v)}|\qquad(z\in\RR^d) ,
\end{equation}
where \(v\) is the left end point of an interval of the length \(\delta\). For the cone
\begin{equation}\label{eq:conenorm}
|z|_\theta=|y+\ang{v,x}+t\vphi(v)|+\delta\,|x+t\vphi'(v)|+\delta^2|t|\qquad\bigl(z=(y,x,t)\in\RR\times\RR^n\times\RR\bigr) .
\end{equation}
The boxes for the spectra are given in Section~\ref{sec:examples}.

\begin{theorem}\label{thm:main}
Let \(S\) be one of the following surfaces, and \(p_S\) the number next to it.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The graph of \(\vphi\) in \(\RR^{n+1}\), and \(p_S=2(n+2)/n\).
\item The curve \(\{\gamma(s):0\le s\le1\}\) in \(\RR^d\), \(d\ge2\), where \(\gamma\in C^d\) and the vectors \(\gamma'(s),\dots,\gamma^{(d)}(s)\) are linearly independent for all \(s\), and \(p_S=d(d+1)\).
\item The cone \(\{(s,s\xi,s\vphi(\xi)):1\le s\le2,\ \xi\in[0,1]^n\}\) in \(\RR^{n+2}\), and \(p_S=2(n+2)/n\).
\end{enumerate}
Let \(2<p\le p_S\), \(A\ge1\) and \(\eps>0\). There is a number \(C_\eps\) with the following property. Let \(\delta=2^{-j}\), and for every cap \(\theta\) with the side length \(\delta\) let \(f_\theta\in L^2\) be a function with the spectrum in \(\theta\), and \(g_\theta\) a positive measurable function with
\begin{equation}\label{eq:slow}
g_\theta(z)\le A\,(1+|z-z'|_\theta)^A\,g_\theta(z')\qquad\text{for all }z,z' .
\end{equation}
Then
\begin{equation}\label{eq:main}
\int\Bigl|\sum_\theta f_\theta\Bigr|^p\Bigl(\sum_\theta g_\theta\Bigr)^{1-\frac p2}dz\le C_\eps\,\delta^{-\eps}\sum_\theta\int|f_\theta|^p\,g_\theta^{1-\frac p2}\,dz .
\end{equation}
\end{theorem}

The condition \eqref{eq:slow} means that \(g_\theta\) is nearly constant on the translates of the set \(|z|_\theta\le1\) and does not grow or decrease faster than a power. If all \(g_\theta\) are constant, then \(g_\theta=\|f_\theta\|_{L^p}^2\) is the best choice, and \eqref{eq:main} becomes
\begin{equation}\label{eq:decoupling}
\Bigl\|\sum_\theta f_\theta\Bigr\|_{L^p}\le C_\eps\,\delta^{-\eps}\Bigl(\sum_\theta\|f_\theta\|_{L^p}^2\Bigr)^{\frac12} .
\end{equation}
This is the decoupling theorem of Bourgain and Demeter \cite{BoDe15} in (a) and (c), and of Bourgain, Demeter and Guth \cite{BDG16} in (b). We do not prove it again. We use it, but only for caps whose size depends on \(\eps\) and not on \(\delta\). So the theorem says that decoupling with constant weights implies decoupling with variable weights. In Section~\ref{sec:general} we prove this for every family of caps that is invariant under affine rescaling, and also for exponents \(p\) for which a power of \(\delta\) is lost.

\subsection{Refined decoupling}

In the applications the \(f_\theta\) are sums of wave packets. For every \(\theta\) let \(\cT_\theta\) be a finite set of boxes \(T=\{z:|z-z_T|_\theta\le1\}\), such that no point belongs to more than \(C_0\) of them. For \(T\in\cT_\theta\) let \(f_T\) be a function with the spectrum in \(\theta\) and
\begin{equation}\label{eq:packet}
|f_T(z)|\le a_T\,(1+|z-z_T|_\theta)^{-N_1} .
\end{equation}
Let \(1^*_T(z)=(1+|z-z_T|_\theta)^{-N}\). This function is comparable to \(1\) on \(T\) and small far away from \(T\). Let \(\cT\) be the union of all \(\cT_\theta\).

\begin{corollary}\label{cor:packets}
Let \(S\), \(p\) and \(\eps\) be as in Theorem~\ref{thm:main}, let \(N\ge1\), and let \(N_1\) be large in comparison with \(N\), \(p\) and the dimension. Then for all positive numbers \(\mu_T\)
\begin{equation}\label{eq:packets}
\int\Bigl|\sum_{T\in\cT}f_T\Bigr|^p\Bigl(\sum_{T\in\cT}\mu_T1^*_T\Bigr)^{1-\frac p2}dz\le C_\eps\,\delta^{-\eps}\sum_{T\in\cT}\mu_T^{1-\frac p2}\,a_T^p\,|T| .
\end{equation}
\end{corollary}

For \(\mu_T=1\) the sum \(M(z)=\sum_T1^*_T(z)\) is essentially the number of the boxes that contain \(z\), and we get
\begin{equation}\label{eq:classical}
\int_{\{M\le m\}}\Bigl|\sum_Tf_T\Bigr|^p\,dz\le C_\eps\,\delta^{-\eps}\,m^{\frac p2-1}\sum_Ta_T^p\,|T| .
\end{equation}
This is refined decoupling. Guth, Iosevich, Ou and Wang \cite[Theorem~4.2]{GIOW20} found it for (a) and for packets with nearly the same norm in their work on distance sets, after similar inequalities of Du, Guth and Li \cite{DGL17}. For (b) it is due to Demeter, Guth and Wang \cite{DGW20} if \(d=3\) and to Carbery, Li, Pang and Yung \cite{CLPY26} for all \(d\) and curves of class \(C^{d+1}\). For the cone in \(\RR^3\) it is due to Gan, Guo, Guth, Harris, Maldague and Wang \cite{GGGHMW26}, and for the light cone in \(\RR^d\), \(d\ge5\), to Du, Harris and Li \cite[Theorem~3.1]{DHL26}. Harris \cite{Har18} had proved refined Strichartz inequalities for the wave equation in all dimensions before. In \eqref{eq:packets} the packets have arbitrary weights \(\mu_T\), and the number of boxes can be different at every point; for the paraboloid this is \cite[Proposition~2.6]{OAI26}. Weights of another kind, which stand only on the left side and satisfy conditions on balls, are in the refined decoupling estimates of Du, Ou, Ren and Zhang \cite{DORZ23} and of Kim \cite{Kim26}. The tails of \(1^*_T\) are important. If one counts only the boxes \(T\) themselves, then the inequality can fail, because many packets can be large at a point that lies just outside of all their boxes \cite{SiPa26}.

Another choice is \(\mu_T=a_T^2\), or directly \(g_\theta=|f_\theta|^2*w_\theta\), where
\begin{equation}\label{eq:weight}
w_\theta(z)=c_\theta\,(1+|z|_\theta)^{-N},\qquad\int w_\theta\,dz=1,
\end{equation}
and \(N\) is larger than the dimension. Then \(|f_\theta|^2\le C\,g_\theta\) (Lemma~\ref{lem:constancy}), and we get one inequality for \(f=\sum_\theta f_\theta\) alone:
\begin{equation}\label{eq:mass}
\int|f|^p\Bigl(\sum_\theta|f_\theta|^2*w_\theta\Bigr)^{1-\frac p2}dz\le C_\eps\,\delta^{-\eps}\sum_\theta\|f_\theta\|_{L^2}^2 .
\end{equation}
Both sides are homogeneous of degree \(2\), and both change by the same factor under affine maps. This is why the inequality can be proved by a change of scale. If one replaces the sum in the bracket by its supremum, then one gets an inequality that was known to Fu, Guth, Maldague and Wang; see \cite[(11)]{CLPY26}.

For the Schr\"odinger equation \eqref{eq:mass} says that the norm in \(L^p\) on a time interval of the length \(T\) is small if the mass is not concentrated in balls with the radius \(\sqrt T\).

\begin{corollary}\label{cor:strichartz}
Let \(p=\frac{2(n+2)}n\), \(N>n\), \(\eps>0\), \(T>0\) and \(\lambda\ge T^{-1/2}\). Let \(f\in L^2(\RR^n)\), \(f\ne0\), with \(\hat f(\xi)=0\) for \(|\xi|>\lambda\). Let \(u(x,t)=e^{it\Delta}f(x)\) and
\[
m(x,t)=\int_{\RR^n}|u(y,t)|^2\,(1+T^{-\frac12}|x-y|)^{-N}\,dy .
\]
Then
\begin{equation}\label{eq:strichartz}
\int_0^T\!\!\int|u|^p\,m^{-\frac2n}\,dx\,dt\le C_\eps\,(\lambda^2T)^\eps\,\|f\|_{L^2}^2 .
\end{equation}
The same is true, with a number \(C_\eps\) that does not depend on the torus, for functions \(f\) on a torus \(\RR^n/(l_1\ZZ\times\dots\times l_n\ZZ)\), if \(m\) is defined with the periodic function \(u\) on \(\RR^n\) and the integral over \(x\) in \eqref{eq:strichartz} and the norm of \(f\) are taken over the torus.
\end{corollary}

We divide \(\RR^n\times[0,T]\) into boxes with the side length \(\sqrt T\) in \(x\) and \(\sqrt T/\lambda\) in \(t\). On every box \(m\) is nearly constant, and its values on the boxes with the same time add up to at most \(C\,\|f\|_{L^2}^2\). So by Jensen's inequality \eqref{eq:strichartz} contains the refined Strichartz inequality of Du, Guth and Li \cite{DGL17} for \(n=1\) and of Du, Guth, Li and Zhang \cite{DGLZ18} for all \(n\): if \(u\) has the same norm in \(L^p\) on all boxes of a union \(Y\) of such boxes, and if at every time the number of these boxes is \(0\) or at least \(\sigma\), then \(\|u\|_{L^p(Y)}\le C_\eps\,(\lambda^2T)^\eps\,\sigma^{-1/(n+2)}\,\|f\|_{L^2}\). For \(s>0\) and \(f\in H^s(\RR^n)\) we also get
\begin{equation}\label{eq:sobolev}
\int_0^1\!\!\int|u|^p\,dx\,dt\le C_s\,\sup_{0\le t\le1,\,x\in\RR^n}\Bigl(\int_{|y-x|\le1}|u(y,t)|^2\,dy\Bigr)^{\frac2n}\|f\|_{H^s}^2 .
\end{equation}
On the torus \(\TT^n\), where all \(l_i\) are \(1\), the function \(m\) is at most \(C\,\|f\|_{L^2}^2\) if \(T=1\), and \eqref{eq:strichartz} gives the inequality \(\|u\|_{L^p([0,1]\times\TT^n)}\le C_\eps\lambda^\eps\|f\|_{L^2}\) of Bourgain and Demeter. For smaller \(T\) it contains more.

By H\"older's inequality \eqref{eq:mass} is an inequality with weights in \(L^2\). Let \(q=\frac p{p-2}\).

\begin{corollary}\label{cor:ciw}
Let \(S\), \(p\) and \(\eps\) be as in Theorem~\ref{thm:main}, and let \(f=\sum_\theta f_\theta\), where \(f_\theta\in L^2\) has its spectrum in \(\theta\). For all measurable functions \(W\ge0\)
\[
\int|f|^2\,W\,dz\le C_\eps\,\delta^{-\eps}\,\sup_{\theta,z}\bigl(W^q*w_\theta(z)\bigr)^{\frac1q}\,\sum_\theta\|f_\theta\|_{L^2}^2 .
\]
\end{corollary}

This is due to Carbery, Iliopoulou and Wang \cite{CIW24} for (a), to Carbery, Li, Pang and Yung \cite{CLPY26} for (b), and to Demeter for the cone in \(\RR^3\) and characteristic functions \(W\); see \cite[Theorem~4.2]{Ort26}. In \cite[Theorem~4.1]{CIW24} and \cite[Theorem~2.2]{CLPY26} it is also shown that refined decoupling is equivalent to an inequality with weights. With \(G=\sum_\theta|f_\theta|^2*w_\theta\) in place of a sum over wave packets it is
\[
\int|f|^2\,W\,dz\le C_\eps\,\delta^{-\eps}\Bigl(\int W^q\,G\,dz\Bigr)^{\frac1q}\Bigl(\sum_\theta\|f_\theta\|_{L^2}^2\Bigr)^{\frac2p} .
\]
This follows from \eqref{eq:mass} by H\"older's inequality, and for \(W=|f|^{p-2}G^{1-\frac p2}\) it gives \eqref{eq:mass} back. So \eqref{eq:mass} is another form of their inequality, and we add a short proof.

\subsection{Weights with given integrals over tubes}\label{sec:introtubes}

Let \(u=e^{it\Delta}f\) with \(\hat f=0\) outside of \([0,1]^n\). For \(1\le r\le s\) let \(\cT(r,s)\) be the set of all tubes
\begin{equation}\label{eq:tubes}
\{(x,t):|x-x_0-2tv|\le r,\ t_0\le t\le t_0+s\}\qquad\text{with }x_0\in\RR^n,\ t_0\in\RR,\ v\in[0,1]^n .
\end{equation}
For a measurable function \(H\) on \(\RR^{n+1}\) with \(0\le H\le1\) let \(H_{r,s}\) be the supremum of the integrals of \(H\) over the tubes in \(\cT(r,s)\).

\begin{theorem}\label{thm:tubes}
Let \(R\ge1\), \(\eps>0\), and let \(0\le H\le1\) be a measurable function on \(\RR^{n+1}\) with \(H(x,t)=0\) for \(t\notin[0,R]\). For all \(f\in L^2(\RR^n)\) with \(\hat f=0\) outside of \([0,1]^n\)
\begin{equation}\label{eq:tubeestimate}
\int|e^{it\Delta}f|^2\,H\,dx\,dt\le C_\eps\,R^\eps\,\sup_{1\le\lambda\le\sqrt R}\Lambda(\lambda)^{\frac2{(n+1)(n+2)}}\,\|f\|_{L^2}^2
\end{equation}
with
\[
\Lambda(\lambda)=\lambda^{-(n+2)}\,H_{\lambda,\lambda^2}\,\min\Bigl\{\bigl(H_{\sqrt R,R}\bigr)^{n+1},\ H_{R/\lambda,R}\,\bigl(H_{\sqrt R,\lambda\sqrt R}\bigr)^n,\ \bigl(H_{\lambda,\lambda^2}\bigr)^{\frac n2}\bigl(H_{R/\lambda,R}\bigr)^{\frac{n+2}2}\Bigr\} .
\]
\end{theorem}

If \(H\) is the characteristic function of a tube in \(\cT(\sqrt R,R)\) or of a ball with the radius \(R\), then \(\Lambda(\lambda)^{2/((n+1)(n+2))}\) is comparable to \(R\) for \(\lambda=\sqrt R\), and this is the right size for suitable \(f\). Since \(H_{\lambda,\lambda^2}\le C\lambda^{n+2}\), the first term in the minimum gives at most the factor \(C(H_{\sqrt R,R})^{2/(n+2)}\), which also follows from Corollary~\ref{cor:ciw}. The second one is made for weights of fractional dimension. The third one gives the factor \(\sup_\lambda(\lambda^{-2}H_{\lambda,\lambda^2}H_{R/\lambda,R})^{1/(n+1)}\). For \(n=1\) this also follows from a theorem of Kim and Ko \cite[Theorem~2.2]{KiKo25}, which is, as they remark, essentially due to Carbery and Seeger \cite{CaSe00}.

The condition \(H\le1\) is used only in the last step of the proof. For all measurable functions \(H\ge0\) with \(H(x,t)=0\) for \(t\notin[0,R]\) the proof gives
\begin{equation}\label{eq:unitcubes}
\sum_q\Bigl(\int_qH\,dz\Bigr)^{\frac2{n+1}}\sup_q|e^{it\Delta}f|^2\le C_\eps\,R^\eps\,\sup_{1\le\lambda\le\sqrt R}\Lambda(\lambda)^{\frac2{(n+1)(n+2)}}\,\|f\|_{L^2}^2 ,
\end{equation}
where \(q\) runs through the cubes with the side length \(1\) of a lattice. For \(0\le H\le1\) this is stronger than \eqref{eq:tubeestimate}. For weights of dimension \(n\) it contains \cite[Proposition~4.3]{OAI26}.

\begin{corollary}\label{cor:duzhang}
Let \(H\) and \(f\) be as in Theorem~\ref{thm:tubes}. Let \(b(r)\) be the supremum of the integrals of \(H\) over the balls in \(\RR^{n+1}\) with the radius \(r\), and \(\Gamma\) the supremum of \(b(r)\,b(R/r)\) for \(1\le r\le\sqrt R\). Then
\[
\int|e^{it\Delta}f|^2\,H\,dx\,dt\le C_\eps\,R^\eps\,\bigl(\Gamma\,b(\sqrt R)^n\bigr)^{\frac2{(n+1)(n+2)}}\,\|f\|_{L^2}^2\le C_\eps\,R^\eps\,\Gamma^{\frac1{n+1}}\,\|f\|_{L^2}^2 .
\]
\end{corollary}

If \(b(r)\le\gamma r^\alpha\) for \(1\le r\le R\), then \(\Gamma\le\gamma^2R^\alpha\). In this case the two estimates are \cite[Theorem~1.6]{DuZh19} and \cite[Corollary~1.7]{DuZh19}. From the second one Du and Zhang derived that \(e^{it\Delta}f(x)\to f(x)\) for almost every \(x\) if \(f\in H^s(\RR^n)\) and \(s>\frac n{2(n+1)}\); for \(n\ge3\) the case of equality is in \cite{OAI26}. If \(b(r)\le\gamma_1r^\alpha\) for \(r\le\sqrt R\) and \(b(r)\le\gamma_2r^\beta\) for \(r\ge\sqrt R\), with \(\alpha\le\beta\), then \(\Gamma\le\gamma_1\gamma_2R^\beta\), and the first estimate is a theorem of Kim \cite[Theorem~1.1 with \(m=d\)]{Kim26}. In these papers \(H\) is the characteristic function of a union of unit cubes. In Section~\ref{sec:concentrated} we derive from Theorem~\ref{thm:tubes} also Kim's estimate for functions whose spectrum is close to a subspace.

There are weights for which Theorem~\ref{thm:tubes} is stronger than all these estimates. For example, let \(n=1\) and \(1\le\rho\le R^{1/3}\), and let \(H\) be the characteristic function of the union of about \(\sqrt R\) discs with the radius \(\rho\), one in each of the squares with the side length \(\sqrt R\) that cover a tube in \(\cT(\sqrt R,R)\). Then \(H_{\lambda,\lambda^2}\le C(1+\lambda^2R^{-1/2})\min(\lambda^3,\lambda\rho,\rho^2)\), \(H_{R/\lambda,R}\le CR^{1/2}\rho^2\) and \(H_{\sqrt R,\lambda\sqrt R}\le C\lambda\rho^2\). Up to \(C_\eps R^\eps\) the theorem gives the factor \(\rho^{3/2}R^{1/6}\), Corollary~\ref{cor:ciw} gives \(\rho^{4/3}R^{1/3}\), Corollary~\ref{cor:duzhang} gives \(\rho^{5/3}R^{1/6}\), and the estimate of Kim and Ko gives \(\rho^{5/4}R^{1/4}\). For \(\rho=R^{1/6}\) these numbers are \(R^{5/12}\), \(R^{5/9}\), \(R^{4/9}\) and \(R^{11/24}\). For \(\rho=R^{1/3}\) the first and the last one are \(R^{2/3}\), and this is the right power, because a wave packet that travels along the tube gives \(c\rho^2\,\|f\|_{L^2}^2\).

\subsection{The proofs}

Pramanik and Seeger \cite{PrSe07} pass from the light cone to other cones, and Bourgain and Demeter \cite[Section~7]{BoDe15} from the paraboloid to other surfaces, by an iteration over the size of the caps. We use such an iteration in the following form. One uses decoupling for caps \(\tau\) of a fixed size \(\frac1K\), maps the part of the surface over each \(\tau\) by an affine map to a surface of the size \(1\), and repeats this. We carry weights along in this iteration. Let \(g_\tau\) be the sum of the \(g_\theta\) with \(\theta\subset\tau\), and let \(B\) be a cube on which all \(g_\tau\) are nearly constant. If decoupling for caps of the size \(\frac1K\) holds with the constant \(D\), then H\"older's inequality in the sum over \(\tau\) gives
\[
\int_B|f|^p\Bigl(\sum_\tau g_\tau\Bigr)^{1-\frac p2}dz\le C\,D^p\sum_\tau\int w_B\,|f_\tau|^p\,g_\tau^{1-\frac p2}\,dz
\]
with a function \(w_B\) that is concentrated near \(B\). We add over \(B\). Every term on the right side is the left side of \eqref{eq:main} for the part of the surface over \(\tau\). An affine map takes this part to a surface of the size \(1\). It changes nothing in \eqref{eq:main} except that the caps with the side length \(\delta\) become caps with the side length \(K\delta\). So we can repeat the step, and this is the whole proof. In the earlier proofs the wave packets, the cubes in space and the caps are divided into classes in which their sizes and numbers are nearly constant, and one shows that the numbers of the tubes at two scales multiply to at most the total number.

The proof of Theorem~\ref{thm:tubes} has the structure of the proofs of Du and Zhang and of Kim. One uses a multilinear estimate for the broad cubes, on which \(n+1\) transversal caps contribute, and decoupling in one dimension less for the narrow cubes. But the inequality that is proved by induction contains arbitrary weights on cubes, and with H\"older's inequality it, too, reproduces itself exactly under the change of scale. OpenAI \cite[Section~4.4]{OAI26} used such an inequality before, for weights of dimension \(n\) and with the theorem of Du and Zhang as an input. Here it is used to prove that theorem.

We know no source for \eqref{eq:main} with arbitrary weights for curves and cones, for \eqref{eq:strichartz} and for Theorem~\ref{thm:tubes}, and no proofs of the results named above that avoid the division into classes. The first two are close to what was known: up to factors \(\delta^{-\eps}\), \eqref{eq:main} can also be derived from \eqref{eq:classical} by dividing the packets into classes.

This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. What is taken from the literature is credited at its place. The new mathematics has not yet been reviewed and understood in full by a human reader.

\subsection{Notation}

The Fourier transform is \(\hat f(\xi)=\int f(x)e^{-i\ang{x,\xi}}\,dx\), and the \emph{spectrum} of \(f\) is the support of \(\hat f\). We write \(e^{it\Delta}f\) for the function with the Fourier transform \(e^{-it|\xi|^2}\hat f(\xi)\). The numbers \(C,C',\dots\) can be different at every place. They depend on the dimension, on \(S\), \(p\), \(A\), \(C_0\), \(N\) and \(N_1\), and on nothing else if we do not say so. \(C_\eps\) depends also on \(\eps\).

\section{Decoupling with variable weights}\label{sec:general}

\subsection{A general theorem}\label{sec:generaltheorem}

Let \(d\ge1\), \(p>2\), and let \(Q\subset\RR^d\) be a compact set with interior points. For every \(j\ge0\) let \(\Theta_j\) be a finite set. Every \(\theta\in\Theta_j\) with \(j\ge1\) has a parent in \(\Theta_{j-1}\), and we write \(\theta\subset\tau\) if \(\theta=\tau\) or if \(\theta\) is a descendant of \(\tau\). To every \(\theta\) belongs an affine bijection \(A_\theta(\xi)=b_\theta+L_\theta\xi\) of \(\RR^d\). We put
\[
|z|_\theta=|L_\theta^{\mathsf t}z| ,
\]
where \(L_\theta^{\mathsf t}\) is the transposed matrix, and we say that \(f\) has its spectrum in \(\theta\) if \(\hat f=0\) outside of \(A_\theta(Q)\). We make two assumptions.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item Every \(\theta\) has at least one and at most \(C_0\) children, and \(A_\theta(Q)\subset A_\tau(Q)\) if \(\theta\subset\tau\).
\item There is a number \(\kappa\ge0\), and for every \(\eta>0\) a number \(C_\eta\), such that the following holds. For every \(k\ge1\) there are \(j_k\ge0\) and \(r_k\in(0,1)\) with
\begin{equation}\label{eq:onescale}
\Bigl\|\sum_\sigma F_\sigma\Bigr\|_{L^p(\RR^d)}\le C_\eta\,2^{(\kappa+\eta)k}\Bigl(\sum_\sigma\|F_\sigma\|_{L^p(\RR^d)}^2\Bigr)^{\frac12}
\end{equation}
for all \(j\ge j_k\) and \(\tau\in\Theta_j\). Here \(\sigma\) runs through the elements of \(\Theta_{j+k}\) with \(\sigma\subset\tau\), and the \(F_\sigma\in L^p\) are functions with the spectrum in the \(r_k\)-neighbourhood of \(A_\tau^{-1}A_\sigma(Q)\).
\end{enumerate}
The second assumption is decoupling for a fixed number \(k\) of generations, after the part of the surface that belongs to \(\tau\) has been mapped to the size \(1\).

\begin{theorem}\label{thm:general}
Let \textup{(A)} and \textup{(B)} be satisfied, and let \(A\ge1\) and \(\eps>0\). Then there is a number \(C\) such that for all \(j\ge0\), all functions \(f_\theta\in L^2(\RR^d)\) with the spectrum in \(\theta\in\Theta_j\) and all positive measurable functions \(g_\theta\) with \eqref{eq:slow}
\[
\int\Bigl|\sum_{\theta\in\Theta_j}f_\theta\Bigr|^p\Bigl(\sum_{\theta\in\Theta_j}g_\theta\Bigr)^{1-\frac p2}dz\le C\,2^{(p\kappa+\eps)j}\sum_{\theta\in\Theta_j}\int|f_\theta|^p\,g_\theta^{1-\frac p2}\,dz .
\]
\end{theorem}

\begin{proof}
\emph{H\"older's inequality.} For numbers \(a_i\ge0\) and \(m_i>0\)
\begin{equation}\label{eq:hoelder}
\Bigl(\sum_ia_i^2\Bigr)^{\frac p2}=\Bigl(\sum_ia_i^2m_i^{\frac2p-1}\,m_i^{1-\frac2p}\Bigr)^{\frac p2}\le\Bigl(\sum_ia_i^p\,m_i^{1-\frac p2}\Bigr)\Bigl(\sum_im_i\Bigr)^{\frac p2-1} .
\end{equation}
So for \(M\) functions \(f_i\) and positive functions \(g_i\)
\begin{equation}\label{eq:trivial}
\Bigl|\sum_{i\le M}f_i\Bigr|^p\Bigl(\sum_{i\le M}g_i\Bigr)^{1-\frac p2}\le M^{\frac p2}\sum_{i\le M}|f_i|^p\,g_i^{1-\frac p2} .
\end{equation}

\emph{Slowly varying weights.} Let \(\rho\ge1\) and
\[
\tilde g_\theta(z)=\sup_{z'}\,g_\theta(z')\,(1+\rho^{-1}|z-z'|_\theta)^{-A} .
\]
Since \(1+|z|_\theta\le\rho\,(1+\rho^{-1}|z|_\theta)\), we have \(g_\theta\le\tilde g_\theta\le A\rho^Ag_\theta\). Moreover
\begin{equation}\label{eq:veryslow}
\tilde g_\theta(z)\le(1+\rho^{-1}|z-z'|_\theta)^A\,\tilde g_\theta(z')\qquad\text{for all }z,z' .
\end{equation}
If we replace \(g_\theta\) by \(\tilde g_\theta\), then the right side of the inequality in the theorem does not increase, and the left side decreases at most by the factor \((A\rho^A)^{1-\frac p2}\). We shall choose \(\rho\) independently of \(j\) and of the functions. So we may assume that the \(g_\theta\) satisfy \eqref{eq:veryslow}.

\emph{One step.} Let \(j\) be fixed. For \(\tau\in\Theta_i\), \(i\le j\), let \(f_\tau\) and \(g_\tau\) be the sums of the \(f_\theta\) and of the \(g_\theta\) with \(\theta\in\Theta_j\), \(\theta\subset\tau\). By (A) \(f_\tau\) has its spectrum in \(\tau\). Let \(\eta>0\), \(k\ge1\) and \(j_k\le i\le j-k\). We show that there are numbers \(C_1\), which does not depend on \(\eta\), \(k\), \(i\), \(j\) and \(\rho\), and \(\rho_k\) with
\begin{equation}\label{eq:onestep}
\int|f_\tau|^p\,g_\tau^{1-\frac p2}\,dz\le C_1\bigl(C_\eta\,2^{(\kappa+\eta)k}\bigr)^p\sum_\sigma\int|f_\sigma|^p\,g_\sigma^{1-\frac p2}\,dz\qquad(\tau\in\Theta_i,\ \rho\ge\rho_k) ,
\end{equation}
where \(\sigma\) runs through the elements of \(\Theta_{i+k}\) with \(\sigma\subset\tau\).

Let \(y=L_\tau^{\mathsf t}z\), \(F_\sigma(y)=e^{-i\ang{z,b_\tau}}f_\sigma(z)\) and \(G_\sigma(y)=g_\sigma(z)\), and let \(F\) and \(G\) be the sums of the \(F_\sigma\) and of the \(G_\sigma\). Then \(|F(y)|=|f_\tau(z)|\) and \(G(y)=g_\tau(z)\), and \(F_\sigma\) has its spectrum in \(A_\tau^{-1}A_\sigma(Q)\). For \(\theta\subset\tau\) the linear map \(L_\tau^{-1}L_\theta\) maps the set \(Q-Q\) of all differences into itself. Since \(Q-Q\) is bounded and contains a ball with the centre \(0\), the norm of this map is at most a number \(C_2\), and \(|z|_\theta\le C_2|L_\tau^{\mathsf t}z|\). So \eqref{eq:veryslow} gives
\begin{equation}\label{eq:slowafter}
G_\sigma(y)\le(1+C_2\rho^{-1}|y-y'|)^A\,G_\sigma(y') ,
\end{equation}
and the same for \(G\). Let \(\rho_k=\max(1,C_2/r_k)\) and \(\rho\ge\rho_k\). Then these functions are nearly constant on cubes with the side length \(1/r_k\).

Let \(\chi\in\cS(\RR^d)\) be a function with the spectrum in the unit ball and \(|\chi|\ge1\) on the cube \([-\frac12,\frac12]^d\). We divide \(\RR^d\) into cubes \(B\) with the side length \(1/r_k\) and centres \(y_B\). The function \(\chi_B(y)=\chi(r_k(y-y_B))\) has its spectrum in the ball with the radius \(r_k\). So we can use \eqref{eq:onescale} for the functions \(\chi_BF_\sigma\). With \(D=C_\eta2^{(\kappa+\eta)k}\), \(m_\sigma=G_\sigma(y_B)\) and \eqref{eq:hoelder} we get
\[
\int_B|F|^p\,dy\le\|\chi_BF\|_{L^p}^p\le D^p\Bigl(\sum_\sigma\|\chi_BF_\sigma\|_{L^p}^2\Bigr)^{\frac p2}\le D^p\Bigl(\sum_\sigma m_\sigma^{1-\frac p2}\,\|\chi_BF_\sigma\|_{L^p}^p\Bigr)\,G(y_B)^{\frac p2-1} .
\]
By \eqref{eq:slowafter} \(G(y)^{1-\frac p2}\le C\,G(y_B)^{1-\frac p2}\) for \(y\in B\), and \(m_\sigma^{1-\frac p2}\le(1+r_k|y-y_B|)^{A(\frac p2-1)}\,G_\sigma(y)^{1-\frac p2}\) for all \(y\). Therefore
\[
\int_B|F|^p\,G^{1-\frac p2}\,dy\le C\,D^p\sum_\sigma\int\psi(r_k(y-y_B))\,|F_\sigma|^p\,G_\sigma^{1-\frac p2}\,dy
\]
with \(\psi(y)=|\chi(y)|^p(1+|y|)^{A(\frac p2-1)}\). The sum of the functions \(\psi(r_k(y-y_B))\) over all \(B\) is bounded by a number that does not depend on \(k\). So we can add over \(B\). When we go back to \(z\), both sides get the same factor. This proves \eqref{eq:onestep}.

\emph{Iteration.} Let \(\eta=\frac\eps{2p}\), and let \(k\) be so large that \(C_1C_\eta^p\le2^{\eps k/2}\). Then the factor in \eqref{eq:onestep} is at most \(2^{(p\kappa+\eps)k}\). Let \(\rho=\rho_k\). If \(j\ge j_k+k\), then we choose \(i\) with \(j_k\le i<j_k+k\) such that \(j-i\) is a multiple of \(k\). We use \eqref{eq:trivial} for the functions \(f_\tau\) with \(\tau\in\Theta_i\), whose number is at most a constant, and then \(\frac{j-i}k\) times \eqref{eq:onestep}. This gives the theorem. If \(j<j_k+k\), then \eqref{eq:trivial} is enough.
\end{proof}

If the exponent \(2\) in \eqref{eq:onescale} is replaced by a number \(q\) with \(1\le q<p\), then the same proof gives the inequality with \(1-\frac pq\) in place of \(1-\frac p2\).

\subsection{Surfaces, curves and cones}\label{sec:examples}

We show that the three families in Theorem~\ref{thm:main} satisfy (A) and (B) with \(\kappa=0\). Then the theorem follows, because a larger set \(Q\) only makes it stronger.

(a) Let \(\Theta_j\) be the set of the caps with the side length \(\delta=2^{-j}\). For \(\theta\in\Theta_j\) let \(A_\theta(\xi,\tau)\) be the point in \eqref{eq:box}, and \(Q=\{|\xi|\le a,|\tau|\le b\}\). Then \(|L_\theta^{\mathsf t}z|\) and \eqref{eq:norm} are comparable. Let \(\sigma\subset\theta\) be caps with the side lengths \(\omega\delta\) and \(\delta\), and let \(v+\delta w\) and \(v\) be their corners, so that \(w\in[0,1]^n\). Then \(A_\theta^{-1}A_\sigma(\xi,\tau)\) is the point
\begin{equation}\label{eq:composition}
\Bigl(w+\omega\xi,\ \frac{\vphi(v+\delta w)-\vphi(v)-\delta\ang{\vphi'(v),w}}{\delta^2}+\omega\,\frac{\ang{\vphi'(v+\delta w)-\vphi'(v),\xi}}\delta+\omega^2\tau\Bigr) .
\end{equation}
Both quotients are bounded for \(|\xi|\le a\). So for \(\omega\le\frac12\), \(a\ge2\sqrt n\) and large \(b\) this point belongs to \(Q\) if \((\xi,\tau)\in Q\). This is (A). For fixed \(\omega=2^{-k}\) and \(\delta\to0\) the point \eqref{eq:composition} converges to
\[
\bigl(w+\omega\xi,\ \tfrac12\ang{Pw,w}+\omega\ang{Pw,\xi}+\omega^2\tau\bigr),\qquad P=\vphi''(v),
\]
uniformly in \(v\), \(w\) and \((\xi,\tau)\in Q\), because \(\vphi''\) is continuous. The difference of the last coordinate and \(\frac12\ang{P(w+\omega\xi),w+\omega\xi}\) is at most \(C\omega^2\). So for \(r_k=\omega^2\) and small \(\delta\) the \(r_k\)-neighbourhood of \(A_\theta^{-1}A_\sigma(Q)\) is contained in the box of a cap of the paraboloid \(\{(\xi,\frac12\ang{P\xi,\xi})\}\) with the centre over \(w\) and the diameter \(C\omega\). After a linear map \(P\) is the unit matrix. So (B) with \(\kappa=0\) and \(p\le\frac{2(n+2)}n\) is the theorem of Bourgain and Demeter \cite[Theorem~1.1]{BoDe15} for the paraboloid in \(\RR^{n+1}\). The constants do not depend on \(v\), because the matrices \(\vphi''(v)\) form a compact set of positive definite matrices.

(b) For an interval \(\theta\) of the length \(\delta\) with the left end point \(v\) let
\[
A_\theta(\xi)=\gamma(v)+\sum_{i=1}^d\delta^i\xi_i\,\frac{\gamma^{(i)}(v)}{i!},\qquad Q=\{|\xi_i|\le a_i\text{ for }1\le i\le d\} .
\]
Let \(\sigma\subset\theta\) be an interval of the length \(\omega\delta\) with the left end point \(v+\delta w\). By Taylor's formula the coordinate of \(A_\theta^{-1}A_\sigma(\xi)\) with the number \(i\) is
\begin{equation}\label{eq:curvecomposition}
w^i+\sum_{l=1}^i\binom il\,w^{i-l}\,\omega^l\xi_l+o(1)\qquad(\delta\to0),
\end{equation}
uniformly in \(v\), \(w\), \(\omega\in[0,1]\) and \(\xi\in Q\). The coefficient of \(\xi_i\) in the sum is \(\omega^i\). So if we choose \(a_1,a_2,\dots\) one after the other and sufficiently large, then there is \(\delta_0>0\) such that (A) holds for \(\delta\le\delta_0\) and \(\omega\le\frac12\). We let \(\Theta_0\) consist of intervals of a length smaller than \(\delta_0\). By \eqref{eq:trivial} this is no restriction. Without \(o(1)\) and for \(\omega=2^{-k}\) the point \eqref{eq:curvecomposition} runs through the box that belongs to the interval \([w,w+\omega]\) and to the curve \((s,s^2,\dots,s^d)\). The \(o(1)\) and the neighbourhoods with the radius \(r_k=2^{-dk}\) only make these boxes larger by a constant factor if \(\delta\) is small. So (B) with \(\kappa=0\) and \(p\le d(d+1)\) is the theorem of Bourgain, Demeter and Guth \cite{BDG16}; see also \cite{GLYZ21}.

(c) Let \(v\) and \(\delta\) be as in (a), and
\[
A_\theta(s,\xi,\tau)=\bigl(s,\ sv+\delta\xi,\ s\vphi(v)+\delta\ang{\vphi'(v),\xi}+\delta^2\tau\bigr),\qquad Q=\{1\le s\le2,\ |\xi|\le a,\ |\tau|\le b\} .
\]
These maps are linear, and \eqref{eq:composition} is replaced by the point with the first coordinate \(s\), the second coordinate \(sw+\omega\xi\) and the third coordinate
\[
s\,\frac{\vphi(v+\delta w)-\vphi(v)-\delta\ang{\vphi'(v),w}}{\delta^2}+\omega\,\frac{\ang{\vphi'(v+\delta w)-\vphi'(v),\xi}}\delta+\omega^2\tau .
\]
We conclude as in (a). In the limit the boxes belong to sectors of the cone \(\{(s,s\xi,\frac s2\ang{P\xi,\xi})\}\), with angles comparable to \(\omega\) and the thickness \(C\omega^2\). By a linear map this cone becomes a part of the cone \(\{(\zeta,|\zeta|):\zeta\in\RR^{n+1}\}\). So (B) with \(\kappa=0\) and \(p\le\frac{2(n+2)}n\) is \cite[Theorem~1.2]{BoDe15}.

In the same way one can treat surfaces of higher codimension that are given by quadratic forms, with the exponents in \cite{GOZZ23}, and other surfaces that are invariant under translations and dilations of the parameters.

\section{Local masses and wave packets}\label{sec:masses}

In this section \(\Theta_j\), \(A_\theta\), \(Q\) and \(d\) are as in Section~\ref{sec:generaltheorem}, with \(\kappa=0\), and \(\delta=2^{-j}\). The function \(w_\theta\) is defined by \eqref{eq:weight} with \(N>d\).

\begin{lemma}\label{lem:constancy}
If \(f_\theta\in L^2(\RR^d)\) has its spectrum in \(\theta\), then \(|f_\theta|^2\le C\,|f_\theta|^2*w_\theta\).
\end{lemma}

\begin{proof}
Let \(\chi\in\cS(\RR^d)\) with \(\hat\chi=1\) on \(Q\), and \(\chi_\theta(z)=|\det L_\theta|\,e^{i\ang{z,b_\theta}}\chi(L_\theta^{\mathsf t}z)\). Then \(\hat\chi_\theta=1\) on \(A_\theta(Q)\), and so \(f_\theta=f_\theta*\chi_\theta\). By the inequality of Cauchy and Schwarz \(|f_\theta|^2\le\|\chi_\theta\|_{L^1}\,|f_\theta|^2*|\chi_\theta|\), and \(|\chi_\theta|\le C\,w_\theta\).
\end{proof}

\begin{proof}[Proof of \eqref{eq:mass} and Corollary~\ref{cor:ciw}]
We leave out the \(\theta\) with \(f_\theta=0\). The functions \(g_\theta=|f_\theta|^2*w_\theta\) are positive, and they satisfy \eqref{eq:slow} because \(w_\theta(z)\le(1+|z-z'|_\theta)^N\,w_\theta(z')\). By the lemma \(|f_\theta|^p\,g_\theta^{1-\frac p2}\le C\,|f_\theta|^2\). So \eqref{eq:mass} follows from Theorem~\ref{thm:general}. Let \(G=\sum_\theta g_\theta\). H\"older's inequality with the exponents \(\frac p2\) and \(q\) gives
\[
\int|f|^2\,W\,dz=\int|f|^2G^{\frac2p-1}\;G^{\frac1q}W\,dz\le\Bigl(\int|f|^p\,G^{1-\frac p2}\,dz\Bigr)^{\frac2p}\Bigl(\int W^qG\,dz\Bigr)^{\frac1q} ,
\]
and the last integral is \(\sum_\theta\int(W^q*w_\theta)\,|f_\theta|^2\,dz\), because \(w_\theta(-z)=w_\theta(z)\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:packets}]
Let \(g_\theta\) be the sum of \(\mu_T1^*_T\) over \(T\in\cT_\theta\), and \(f_\theta\) the sum of the \(f_T\). Again we leave out the \(\theta\) with \(\cT_\theta=\emptyset\). The functions \(g_\theta\) satisfy \eqref{eq:slow} with \(A=N\). We fix \(z\) and write \(b_T=(1+|z-z_T|_\theta)^{-1}\). For \(M>d\) the sum of \(b_T^M\) over \(T\in\cT_\theta\) is at most \(C_M\). Let \(\frac1p+\frac1{p'}=1\) and \(\nu=\frac{p-2}{2(p-1)}<\frac12\). By \eqref{eq:packet} and H\"older's inequality
\[
|f_\theta(z)|\le\sum_T\bigl(a_T\,\mu_T^{\frac1p-\frac12}\,b_T^{N_1-M}\bigr)\bigl(\mu_T^{\frac12-\frac1p}\,b_T^M\bigr)\le\Bigl(\sum_Ta_T^p\,\mu_T^{1-\frac p2}\,b_T^{p(N_1-M)}\Bigr)^{\frac1p}\Bigl(\sum_T\mu_T^\nu\,b_T^{p'M}\Bigr)^{\frac1{p'}} .
\]
By H\"older's inequality again the last sum is at most \(C\,\bigl(\sum_T\mu_Tb_T^N\bigr)^\nu=C\,g_\theta(z)^\nu\), if \(M\) is large. Since \(\nu(p-1)=\frac p2-1\), we get
\[
|f_\theta(z)|^p\,g_\theta(z)^{1-\frac p2}\le C\sum_Ta_T^p\,\mu_T^{1-\frac p2}\,b_T^{p(N_1-M)} .
\]
For \(p(N_1-M)>d\) the integral of \(b_T^{p(N_1-M)}\) over \(z\) is at most \(C|T|\). Now \eqref{eq:packets} follows from Theorem~\ref{thm:general}.
\end{proof}

\subsection*{The Schr\"odinger equation}

For Corollary~\ref{cor:strichartz} we have to compare masses at different times.

\begin{lemma}\label{lem:orthogonality}
Let \(N>0\). There is a number \(L\) that depends only on \(n\) and \(N\), with the following property. Let \(\delta>0\) and \(B\ge1\), and let \(b_1,b_2,\dots\in C_c^\infty(\RR^n)\) be functions with \(|\partial^\alpha b_i|\le B^{|\alpha|}\delta^{-|\alpha|}\) for \(|\alpha|\le L\), such that no point belongs to more than \(C_0\) of their supports. Then for all \(h\in L^2(\RR^n)\) and \(x\in\RR^n\)
\[
\sum_i\int|b_i(D)h(y)|^2\,(1+\delta|x-y|)^{-N}\,dy\le C\,B^{2L}\int|h(y)|^2\,(1+\delta|x-y|)^{-N}\,dy ,
\]
where \(b_i(D)h\) is the function with the Fourier transform \(b_i\hat h\).
\end{lemma}

\begin{proof}
First let \(h=0\) outside of a cube \(q\) with the side length \(\delta^{-1}\) and the centre \(y_q\). We may assume that \(y_q=0\). If we multiply \(b_i(D)h\) by \((\delta y)^\alpha\), then \(b_i\hat h\) is replaced by \((i\delta\partial)^\alpha(b_i\hat h)\). The norms of \((\delta\partial)^\beta\hat h\) in \(L^2\) are at most \(C\|h\|_{L^2}\), because \(|\delta y|\le C\) on \(q\). So by Plancherel's theorem
\[
\sum_i\int|b_i(D)h(y)|^2\,(1+\delta|y-y_q|)^{N+n+1}\,dy\le C\,B^{2L}\,\|h\|_{L^2}^2
\]
for a suitable \(L\). In general we write \(h=\sum_qh1_q\) with the cubes of a lattice. By the inequality of Cauchy and Schwarz \(|b_i(D)h|^2\) is at most \(C\sum_q|b_i(D)(h1_q)|^2(1+\delta|y-y_q|)^{n+1}\), and \((1+\delta|x-y|)^{-N}\le(1+\delta|x-y_q|)^{-N}(1+\delta|y-y_q|)^N\). We add over \(q\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:strichartz}]
If we replace \(f(x)\) by \(\lambda^{-n/2}f(x/\lambda)\) and \((x,t)\) by \((\lambda x,\lambda^2t)\), then both sides of \eqref{eq:strichartz} do not change, since \(\frac{np}2=n+2\). So let \(\lambda=1\) and \(R=T\ge1\), and let \(\delta=2^{-j}\) with \(\frac14<\delta^2R\le1\). We use the theorem for the surface \(\{(\xi,-|\xi|^2)\}\) over the cube \([-1,1]^n\). This is the case (a) for \(\vphi(\xi)=|\xi|^2\) after a reflection and a change of the coordinates. Here \(|z|_\theta=\delta|x-2tv|+\delta^2|t|\).

\emph{The pieces.} Let \(1=\sum_\theta\chi_\theta\) on the unit ball, where \(\chi_\theta\in C_c^\infty(\RR^n)\) vanishes for \(|\xi-v_\theta|\ge C\delta\) and \(|\partial^\alpha\chi_\theta|\le C_\alpha\delta^{-|\alpha|}\). Let \(\eta\in\cS(\RR)\) be a function with the spectrum in \([-1,1]\) and \(|\eta|\ge1\) on \([0,1]\). Let \(u_\theta=e^{it\Delta}\chi_\theta(D)f\) and \(F_\theta(x,t)=\eta(\frac tR)\,u_\theta(x,t)\). The spectrum of \(F_\theta\) is contained in the set of all \((\xi,\tau)\) with \(|\xi-v_\theta|\le C\delta\) and \(|\tau+|\xi|^2|\le\frac1R\le4\delta^2\). So it is in \(\theta\) if \(C_0\) is large. We have \(\sum_\theta\|F_\theta\|_{L^2}^2\le CR\,\|f\|_{L^2}^2\).

\emph{The masses.} Let \(g_\theta=|F_\theta|^2*w_\theta\), where the exponent in \(w_\theta\) is \(2N'\) with a large \(N'\). We show that
\begin{equation}\label{eq:massbound}
\sum_\theta g_\theta(x,t)\le C\,\delta^n\,m(x,t)\qquad\text{for all }(x,t) .
\end{equation}
Since \(c_\theta\le C\delta^{n+2}\), \(g_\theta(x,t)\) is at most
\[
C\,\delta^{n+2}\int(1+\delta^2|t-s|)^{-N'}\int|u_\theta(y,s)|^2\,\bigl(1+\delta|x-y-2(t-s)v_\theta|\bigr)^{-N'}\,dy\,ds .
\]
We substitute \(y+2(s-t)v_\theta\) for \(y\). The function \(|u_\theta(y+2(s-t)v_\theta,s)|\) is the absolute value of \(b_\theta(D)u(\cdot,t)(y)\) with \(b_\theta(\xi)=e^{-i(s-t)|\xi-v_\theta|^2}\chi_\theta(\xi)\), because
\[
(s-t)|\xi|^2-2(s-t)\ang{v_\theta,\xi}=(s-t)|\xi-v_\theta|^2-(s-t)|v_\theta|^2 .
\]
The derivatives of \(b_\theta\) satisfy \(|\partial^\alpha b_\theta|\le C_\alpha(1+\delta^2|s-t|)^{|\alpha|}\delta^{-|\alpha|}\). Let \(N'\ge N\). Then we can replace the exponent \(-N'\) in the inner integral by \(-N\). We use Lemma~\ref{lem:orthogonality} with this \(N\), and \(L\) is the number that belongs to it. So the sum over \(\theta\) of the inner integrals is at most \(C\,(1+\delta^2|t-s|)^{2L}\,m(x,t)\). Now we choose \(N'\ge2L+2\) and integrate over \(s\). This gives \eqref{eq:massbound}.

\emph{The end of the proof.} For \(0\le t\le R\) we have \(|u|\le|\sum_\theta F_\theta|\). So \eqref{eq:massbound} and \eqref{eq:mass} give
\[
\int_0^R\!\!\int|u|^p\,(\delta^nm)^{-\frac2n}\,dx\,dt\le C\int\Bigl|\sum_\theta F_\theta\Bigr|^p\Bigl(\sum_\theta g_\theta\Bigr)^{-\frac2n}dz\le C_\eps\,\delta^{-\eps}R\,\|f\|_{L^2}^2 ,
\]
and \(\delta^{-2}\ge R\). This is \eqref{eq:strichartz}.

\emph{The torus.} Here \(f\) is a trigonometric polynomial. Let \(\psi\in\cS(\RR^n)\) be a function with the spectrum in the unit ball and \(\psi(0)=1\), and let \(c>0\) be so small that \(|\psi(x)|\ge\frac12\) for \(|x|\le c\). We use \eqref{eq:strichartz} for the functions \(f_L(x)=f(x)\,\psi(\frac xL)\) on \(\RR^n\), with \(\lambda+\frac1L\) in place of \(\lambda\), and let \(L\to\infty\). For \(f=e^{i\ang{k,x}}\) the solution is \(e^{i\ang{k,x}-it|k|^2}\,\psi_{t/L^2}\bigl(\frac{x-2tk}L\bigr)\) with \(\psi_s=e^{is\Delta}\psi\). So \(e^{it\Delta}f_L(x)-\psi(\frac xL)\,u(x,t)\) tends to \(0\) uniformly for \(0\le t\le T\), and for the masses \(m_L\) of \(f_L\) the difference \(m_L(x,t)-|\psi(\frac xL)|^2\,m(x,t)\) also tends to \(0\) uniformly. The function \(m\) is continuous, periodic in \(x\) and positive, and so it has a positive lower bound for \(0\le t\le T\). Since \(p-\frac4n=2\), the integrand \(|e^{it\Delta}f_L|^p\,m_L^{-2/n}\) is for \(|x|\le cL\) asymptotically equal to \(|\psi(\frac xL)|^2\,|u|^p\,m^{-2/n}\). Now we divide \eqref{eq:strichartz} for \(f_L\) by \(L^n\). In the limit the left side is at least \(\int_{|x|\le c}|\psi|^2dx\) times the integral over \([0,T]\) of the mean value of \(|u|^pm^{-2/n}\) over the torus, and the right side is \(C_\eps(\lambda^2T)^\eps\,\|\psi\|_{L^2}^2\) times the mean value of \(|f|^2\).
\end{proof}

\begin{proof}[Proof of \eqref{eq:sobolev}]
Let \(f=\sum_{k\ge0}P_kf\), where \(P_0f\) and \(P_kf\) are parts of \(f\) with the spectrum in \(|\xi|\le2\) and in \(2^{k-1}\le|\xi|\le2^{k+1}\) and the kernel of \(P_k\) is bounded by \(C2^{kn}(1+2^k|x|)^{-N-n-1}\). Let \(\mathfrak m\) be the supremum in \eqref{eq:sobolev}, without the exponent. By the inequality of Cauchy and Schwarz \(|P_ku|^2\le C\,|u|^2*2^{kn}(1+2^k|\cdot|)^{-N-n-1}\). So the function \(m\) in Corollary~\ref{cor:strichartz} for \(P_kf\) and \(T=1\) is at most \(C\,\mathfrak m\), and
\[
\|P_ku\|_{L^p([0,1]\times\RR^n)}\le\bigl(C_\eps2^{2(k+1)\eps}\,\mathfrak m^{\frac2n}\bigr)^{\frac1p}\,\|P_kf\|_{L^2}^{\frac2p} .
\]
Since \(\|P_kf\|_{L^2}\le C2^{-ks}\|f\|_{H^s}\), the sum over \(k\) converges for \(\eps<s\).
\end{proof}

\section{Products of several functions}\label{sec:products}

For Theorem~\ref{thm:tubes} we need three estimates with weights for solutions of the Schr\"odinger equation. The first one is Corollary~\ref{cor:ciw}, the third one follows from the multilinear restriction theorem of Bennett, Carbery and Tao \cite{BCT06}, and the second one is due to Du, Guth, Li and Zhang \cite{DGL17,DGLZ18}. We prove it with weights, following an idea of Demeter \cite{Dem20}, who derived it from refined decoupling. For characteristic functions \(H\) there is a similar estimate in \cite[Theorem~5.3]{Kim26}. Let \(p=\frac{2(n+2)}n\), so that \(q=\frac p{p-2}=\frac{n+2}2\).

\begin{proposition}\label{prop:products}
Let \(R\ge1\), \(\vartheta>0\) and \(\eps>0\), and let \(H\ge0\) be a measurable function on \(\RR^{n+1}\) with \(H(x,t)=0\) for \(t\notin[-R,2R]\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item For all \(f\in L^2(\RR^n)\) with \(\hat f=0\) outside of \([0,1]^n\)
\[
\int|e^{it\Delta}f|^2\,H\,dz\le C_\eps\,R^\eps\,\sup_{T\in\cT(\sqrt R,R)}\Bigl(\int_TH^{\frac{n+2}2}\,dz\Bigr)^{\frac2{n+2}}\|f\|_{L^2}^2 .
\]
\item Let \(f_1,\dots,f_{n+1}\in L^2(\RR^n)\) be functions with \(\hat f_i=0\) outside of \([0,1]^n\), such that the determinant of the vectors \((2\xi_i,1)\in\RR^{n+1}\), \(1\le i\le n+1\), has at least the absolute value \(\vartheta\) if every \(\xi_i\) belongs to the support of \(\hat f_i\). Then
\[
\int\prod_{i=1}^{n+1}|e^{it\Delta}f_i|^{\frac2{n+1}}\,H\,dz\le C_{\eps,\vartheta}\,R^\eps\,\sup_{B_0}\Bigl(\sum_{q\subset B_0}\Bigl(\int_qH^{\frac{n+2}2}\,dz\Bigr)^{n+1}\Bigr)^{\frac2{(n+1)(n+2)}}\prod_{i=1}^{n+1}\|f_i\|_{L^2}^{\frac2{n+1}} ,
\]
where \(\RR^{n+1}\) is divided into cubes \(B_0\) with the side length \(R\), and every \(B_0\) into cubes \(q\) whose side length is between \(\sqrt R\) and \(2\sqrt R\).
\item For functions and cubes as in \textup{(b)}
\[
\int\prod_{i=1}^{n+1}|e^{it\Delta}f_i|^{\frac2{n+1}}\,H\,dz\le C_{\eps,\vartheta}\,R^\eps\,\sup_{B_0}\Bigl(\int_{B_0}H^{n+1}\,dz\Bigr)^{\frac1{n+1}}\prod_{i=1}^{n+1}\|f_i\|_{L^2}^{\frac2{n+1}} .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
We may assume that \(R=4^j\), and put \(\delta=2^{-j}\). As in the last section we write \(F_i=\eta(\frac tR)\,e^{it\Delta}f_i=\sum_\theta F_{i,\theta}\), now with \(|\eta|\ge1\) on \([-1,2]\). Then \(\sum_\theta\|F_{i,\theta}\|_{L^2}^2\le CR\,\|f_i\|_{L^2}^2\). Let \(G_i\) be the sum of the functions \(|F_{i,\theta}|^2*w_\theta\), with a large exponent \(N\) in \(w_\theta\). The function \(w_\theta\) is at most \(C\delta^{n+2}\) times a sum of characteristic functions of translates of the tube \(T_\theta=\{|z|_\theta\le1\}\) with positive coefficients whose sum is at most \(C\). This and Corollary~\ref{cor:ciw} give (a), because \(\delta^{n+2}\) with the exponent \(\frac2{n+2}\) is \(\frac1R\). We also see that
\begin{equation}\label{eq:superposition}
G_i\le C\,R^{-\frac{n+2}2}\int1_{T_\theta+z'}\,d\nu_i(\theta,z') ,
\end{equation}
where \(\nu_i\) is a positive measure with the total mass \(\sum_\theta\|F_{i,\theta}\|_{L^2}^2\le CR\,\|f_i\|_{L^2}^2\).

(b) We may assume that \(f_i\ne0\) for all \(i\). Let \(G=\prod_iG_i^{1/(n+1)}\). By \eqref{eq:mass} the integral of \(|F_i|^pG_i^{-2/n}\) is at most \(C_\eps R^{1+\eps}\|f_i\|_{L^2}^2\). Since \(1-\frac p2=-\frac2n\) and \(1-\frac2p=\frac2{n+2}\), we have
\[
\prod_i|F_i|^{\frac2{n+1}}\,H=\prod_i\bigl(|F_i|^p\,G_i^{-\frac2n}\bigr)^{\frac2{p(n+1)}}\cdot\bigl(G\,H^{\frac{n+2}2}\bigr)^{\frac2{n+2}} ,
\]
and the sum of the \(n+2\) exponents is \(1\). So by H\"older's inequality
\begin{equation}\label{eq:producthoelder}
\int\prod_i|F_i|^{\frac2{n+1}}\,H\,dz\le\Bigl(C_\eps\,R^{1+\eps}\prod_i\|f_i\|_{L^2}^{\frac2{n+1}}\Bigr)^{\frac n{n+2}}\Bigl(\int G\,H^{\frac{n+2}2}\,dz\Bigr)^{\frac2{n+2}} .
\end{equation}

Now we use the multilinear Kakeya inequality. Let \(\mathcal L_1,\dots,\mathcal L_{n+1}\) be sets of infinite tubes in \(\RR^{n+1}\) with the radius \(r\) and with directions \((w,1)\), \(|w|\le2\sqrt n\), such that the determinant of the directions of \(n+1\) tubes from different sets has at least the absolute value \(\vartheta\). Then for all coefficients \(c_L\ge0\)
\begin{equation}\label{eq:kakeya}
\int\prod_{i=1}^{n+1}\Bigl(\sum_{L\in\mathcal L_i}c_L1_L\Bigr)^{\frac1n}dz\le C_\vartheta\,r^{n+1}\prod_{i=1}^{n+1}\Bigl(\sum_{L\in\mathcal L_i}c_L\Bigr)^{\frac1n} .
\end{equation}
Bennett, Carbery and Tao \cite{BCT06} proved this in balls with a small loss, which would be enough here, and Guth \cite{Gut10} without loss. The tubes in \eqref{eq:superposition} have a radius comparable to \(\sqrt R\), and their directions are \((2v_\theta,1)\). If \(\delta\) is small in comparison with \(\vartheta\), then the condition on the determinants is satisfied with \(\frac\vartheta2\). For a cube \(B_0\) let \(\nu_i(B_0)\) be the mass of the set of all \((\theta,z')\) for which \(T_\theta+z'\) meets \(B_0\). By \eqref{eq:slow} the \(G_i\) are nearly constant on every cube \(q\), because \(|z|_\theta\le C\) for \(|z|\le\sqrt R\). So
\[
\sum_{q\subset B_0}\sup_qG^{\frac{n+1}n}\le C\,R^{-\frac{n+1}2}\int_{B_0}\prod_iG_i^{\frac1n}\,dz\le C_\vartheta\prod_i\bigl(R^{-\frac{n+2}2}\,\nu_i(B_0)\bigr)^{\frac1n} .
\]
If \(\delta\) is not small, then \(R\) is bounded, and the inequality between the first and the last term is clear. Let \(S\) be the supremum of the sums over \(q\subset B_0\) in (b). By H\"older's inequality
\[
\int_{B_0}G\,H^{\frac{n+2}2}\,dz\le\Bigl(\sum_{q\subset B_0}\sup_qG^{\frac{n+1}n}\Bigr)^{\frac n{n+1}}S^{\frac1{n+1}}\le C_\vartheta\,R^{-\frac{n+2}2}\prod_i\nu_i(B_0)^{\frac1{n+1}}\;S^{\frac1{n+1}} .
\]
Every tube \(T_\theta+z'\) meets at most \(C\) of the cubes \(B_0\). So the sum of the \(\nu_i(B_0)\) over all \(B_0\) is at most \(CR\,\|f_i\|_{L^2}^2\), and by H\"older's inequality the integral of \(GH^{(n+2)/2}\) over \(\RR^{n+1}\) is at most \(C_\vartheta R^{-n/2}\prod_i\|f_i\|_{L^2}^{2/(n+1)}\,S^{1/(n+1)}\). We insert this in \eqref{eq:producthoelder}. The powers of \(R\) are \(R^{\frac{(1+\eps)n}{n+2}}\) and \(R^{-\frac n{n+2}}\), and (b) follows.

(c) For a cube \(B_0\) that meets the support of \(H\) let \(x_0\) be the centre of its projection to \(\RR^n\), and let \(m_i(B_0)^2\) be the integral of \(|f_i(x)|^2(1+R^{-1}|x-x_0|)^{-N}\). By the multilinear restriction theorem of Bennett, Carbery and Tao \cite{BCT06}
\[
\int_{B_0}\prod_{i=1}^{n+1}|e^{it\Delta}f_i|^{\frac2n}\,dz\le C_{\eps,\vartheta}\,R^\eps\prod_{i=1}^{n+1}m_i(B_0)^{\frac2n} ,
\]
because solutions with a bounded spectrum move with bounded speed, and \(|t|\le CR\) on \(B_0\). So by H\"older's inequality with the exponents \(\frac{n+1}n\) and \(n+1\) the part of the integral over \(B_0\) is at most \(C_{\eps,\vartheta}R^\eps\bigl(\int_{B_0}H^{n+1}dz\bigr)^{1/(n+1)}\prod_im_i(B_0)^{2/(n+1)}\). The sum of the numbers \(m_i(B_0)^2\) over these \(B_0\) is at most \(C\,\|f_i\|_{L^2}^2\), and by H\"older's inequality the sum of the products is at most \(C\prod_i\|f_i\|_{L^2}^{2/(n+1)}\).
\end{proof}

For \(H=\prod_i|e^{it\Delta}f_i|^{\frac{p-2}{n+1}}\) on a union \(Y\) of cubes \(q\) and \(H=0\) elsewhere one gets the usual form of (b), an estimate for the norm of \(\prod_i|e^{it\Delta}f_i|^{1/(n+1)}\) in \(L^p(Y)\) if this norm is nearly the same on all these cubes.

\section{Weights with given integrals over tubes}\label{sec:tubes}

\subsection{The inequality for cubes}\label{sec:cubes}

Let \(K\ge2\) be a power of \(2\) and \(\cB\) the set of the cubes \(B\subset\RR^{n+1}\) with the side length \(K^2\) of a lattice. Let \(z_B\) be the centre of \(B\), and \(w_B(z)=(1+K^{-2}|z-z_B|)^{-N}\) with a large \(N\). Let \(p=\frac{2(n+1)}{n-1}\), and \(p=\infty\) for \(n=1\). This is the critical exponent for the paraboloid in \(\RR^n\), one dimension less than in the space where we work. We have \(1-\frac2p=\frac2{n+1}\).

We consider numbers \(h_B\ge0\), \(B\in\cB\), and call \(h=(h_B)\) \emph{admissible for} \(R\) if \(h_B=0\) for all \(B\) that do not meet \(\RR^n\times[-K^2,R+K^2]\). Let \(h_{r,s}\) be the supremum over all tubes in \(\cT(r,s)\) of the sums of \(h_B\) over the \(B\) that meet the tube, and
\begin{multline*}
D_R(h)=\max_m\,K^{-m(n+2)}\;h_{K^{m+2},K^{2m+2}}\,\min\Bigl\{\bigl(h_{\sqrt R,R}\bigr)^{n+1},\\
h_{K^{-m}R,R}\,\bigl(h_{\sqrt R,K^m\sqrt R}\bigr)^n,\ \bigl(h_{K^{m+2},K^{2m+2}}\bigr)^{\frac n2}\bigl(h_{K^{-m}R,R}\bigr)^{\frac{n+2}2}\Bigr\} ,
\end{multline*}
where \(m\) runs through the integers with \(1\le K^m\le\sqrt R\). Let \(A(R)\) be the smallest number with
\begin{equation}\label{eq:cubes}
\sum_{B\in\cB}h_B^{\frac2{n+1}}\,\|w_Be^{it\Delta}f\|_{L^p(\RR^{n+1})}^2\le A(R)\,D_R(h)^{\frac2{(n+1)(n+2)}}\,\|f\|_{L^2}^2
\end{equation}
for all \(f\in L^2(\RR^n)\) with \(\hat f=0\) outside of \([0,1]^n\) and all admissible \(h\). Every \(h_{r,s}\) is at least \(\max_Bh_B\). So \(h_B^{n+2}\le D_R(h)\) for all \(B\). Since \(\|w_Bu\|_{L^p}^2\) is at most \(C_K\) times the integral of \(|u|^2w_B\) for \(u=e^{it\Delta}f\), \(A(R)\) is at most \(C_KR\).

Theorem~\ref{thm:tubes} follows from \(A(R)\le C_\eps R^\eps\), where \(K\) depends on \(\eps\). To see this, let \(h_B=\int_BH\,dz\). By H\"older's inequality and \(0\le H\le1\)
\[
\int_B|u|^2\,H\,dz\le\|u\|_{L^p(B)}^2\Bigl(\int_BH^{\frac{n+1}2}\,dz\Bigr)^{\frac2{n+1}}\le C\,\|w_Bu\|_{L^p}^2\,h_B^{\frac2{n+1}} .
\]
The cubes that meet a tube in \(\cT(r,s)\) are contained in \(C_K\) tubes in \(\cT(r,s)\). So \(h_{r,s}\le C_KH_{r,s}\), and in the same way \(h_{K^{m+2},K^{2m+2}}\le C_KH_{\lambda,\lambda^2}\) for \(\lambda=K^m\). Therefore \(D_R(h)\) is at most \(C_K\) times the supremum of \(\Lambda(\lambda)\). For \eqref{eq:unitcubes} we divide \(B\) into cubes \(q\) with the side length \(1\). Since \(u\) has a bounded spectrum, \(\sup_q|u|\le C_K\|w_Bu\|_{L^p}\), and the sum of \((\int_qH\,dz)^{2/(n+1)}\) over the \(q\subset B\) is at most \(C_Kh_B^{2/(n+1)}\).

We shall prove that for \(R\ge K^6\), \(\eta>0\) and \(\eps'>0\)
\begin{equation}\label{eq:recursion}
A(R)\le C_{K,\eps'}\,R^{\eps'}+C_\eta\,K^\eta\,A(K^{-2}R) ,
\end{equation}
where \(C_\eta\) does not depend on \(K\). For \(\eta=\eps\) and large \(K\) the factor \(C_\eta K^\eta\) is at most \(K^{2\eps}\), and we can use \eqref{eq:recursion} until \(K^{-2l}R\le K^6\). For \(\eps'<\eps\) this gives \(A(R)\le C_{\eps}R^\eps\).

Let \(u=e^{it\Delta}f\). We divide \([0,1]^n\) into cubes \(\tau\) with the side length \(\frac1K\), and \(f=\sum_\tau f_\tau\), \(u_\tau=e^{it\Delta}f_\tau\). For a given \(B\in\cB\) we call \(\tau\) \emph{significant} if \(\|w_Bu_\tau\|_{L^p}\ge\frac12K^{-n}\|w_Bu\|_{L^p}\). The other \(\tau\) contribute at most half of \(\|w_Bu\|_{L^p}\). So
\begin{equation}\label{eq:significant}
\|w_Bu\|_{L^p}\le2\,\Bigl\|w_B\sum_{\tau\text{ significant}}u_\tau\Bigr\|_{L^p} .
\end{equation}

\begin{lemma}\label{lem:simplex}
There is a number \(C_1\) that depends only on \(n\) such that for every set of cubes \(\tau\) one of the following is true.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item There are \(\tau_1,\dots,\tau_{n+1}\) in the set such that the determinant of the vectors \((\xi_i,1)\) has at least the absolute value \(K^{-n}\) for all \(\xi_i\in\tau_i\).
\item There is a hyperplane in \(\RR^n\) such that all points of all \(\tau\) in the set have at most the distance \(\frac{C_1}K\) from it.
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(v_\tau\) be the centre of \(\tau\). We choose \(\tau_1,\dots,\tau_{n+1}\) in the set such that the simplex with the vertices \(v_{\tau_i}\) has the largest volume. Then for every \(i\) all \(v_\tau\) have at most the distance \(l_i\) from the affine hyperplane through the vertices with other numbers, where \(l_i\) is the height of the simplex over this hyperplane. If the volume is \(0\) or \(l_i\le\frac{C_2}K\) for some \(i\), then (ii) is true. Now let \(l_i>\frac{C_2}K\) for all \(i\). Let \(\beta_i\) be the affine function that is \(1\) at \(v_{\tau_i}\) and \(0\) at the other vertices. Its gradient has the length \(\frac1{l_i}<\frac K{C_2}\). So the matrix \((\beta_i(\xi_k))\) with \(\xi_k\in\tau_k\) differs from the unit matrix by \(O(\frac1{C_2})\), and its determinant is at least \(\frac12\) for large \(C_2\). The determinant of the vectors \((\xi_i,1)\) is the product of this number and the determinant for the points \(v_{\tau_i}\), and the latter is at least the product of \(n\) heights. This gives (i).
\end{proof}

\subsection{Narrow cubes}

We call \(B\) \emph{narrow} if (ii) is true for the set of its significant \(\tau\), and \emph{broad} otherwise. For broad cubes (i) is true. First let \(B\) be narrow. Then
\begin{equation}\label{eq:narrow}
\|w_Bu\|_{L^p}^2\le C_\eta\,K^\eta\sum_\tau\|w_Bu_\tau\|_{L^p}^2 .
\end{equation}
For \(n=1\) this is clear, because then at most \(C\) of the \(\tau\) are significant. Let \(n\ge2\). After a rotation the hyperplane is \(\xi_1=a\) with \(|a|\le C\), and we write \(\xi=(\xi_1,\xi')\). Since \(2a\xi_1-|\xi|^2=a^2-(\xi_1-a)^2-|\xi'|^2\), the function
\[
(x',t)\mapsto e^{-ia^2t}\,u_\tau(x_1+2at,x',t)
\]
has for fixed \(x_1\) and significant \(\tau\) its spectrum in the set of the points \((\xi',-|\xi'|^2-(\xi_1-a)^2)\) with \(\xi\in\tau\). This is contained in the box of a cap of the paraboloid in \(\RR^n\) with a diameter comparable to \(\frac1K\), and every cap belongs to at most \(C\) of the significant \(\tau\). So decoupling in \(\RR^n\), localized with the function \(\chi\) in Section~\ref{sec:generaltheorem} to cubes with the side length \(K^2\), gives after integration over \(x_1\)
\[
\Bigl\|\sum_{\tau\text{ significant}}u_\tau\Bigr\|_{L^p(B')}^2\le C_\eta\,K^\eta\sum_\tau\|\bar w_{B'}u_\tau\|_{L^p}^2\qquad(B'\in\cB) ,
\]
where \(\bar w_{B'}\) is defined like \(w_{B'}\) with an exponent that is larger than \(N\). Here we used Minkowski's inequality in \(L^{p/2}\). We take the power with the exponent \(\frac p2\), multiply by \(w_B(z_{B'})^p\), add over \(B'\) and use Minkowski's inequality in \(\ell^{p/2}\). With \eqref{eq:significant} we get \eqref{eq:narrow}.

\emph{The change of scale.} Let \(\xi_\tau\) be the corner of \(\tau\) with the smallest coordinates, and
\[
f'_\tau(y)=K^{\frac n2}e^{-iK\ang{y,\xi_\tau}}f_\tau(Ky),\qquad\Psi_\tau(x,t)=\bigl(K^{-1}(x-2t\xi_\tau),\,K^{-2}t\bigr) .
\]
Then \(\|f'_\tau\|_{L^2}=\|f_\tau\|_{L^2}\), the spectrum of \(f'_\tau\) is contained in \([0,1]^n\), and for \(u'_\tau=e^{it\Delta}f'_\tau\)
\[
|u_\tau(z)|=K^{-\frac n2}\,|u'_\tau(\Psi_\tau z)| .
\]
We assign to \(B\) the cube \(B'\in\cB\) that contains \(\Psi_\tau z_B\), and let \(h'_{B'}\) be the sum of the \(h_B\) over all \(B\) that are assigned to \(B'\). The number of these \(B\) is at most \(CK^{n+2}\), and \(|\Psi_\tau z-\Psi_\tau z_B|\le CK^{-1}|z-z_B|\). So the sum of \(w_B(z)^p\) over them is at most \(C\,w_{B'}(\Psi_\tau z)^p\) if \(Np\ge n+2\). By H\"older's inequality with \(\frac2{n+1}+\frac2p=1\) (for \(n=1\) the sums of the powers \(p\) are suprema)
\begin{equation}\label{eq:rescaling}
\begin{split}
\sum_{B\mapsto B'}h_B^{\frac2{n+1}}\,\|w_Bu_\tau\|_{L^p}^2&\le\bigl(h'_{B'}\bigr)^{\frac2{n+1}}\Bigl(\sum_{B\mapsto B'}\|w_Bu_\tau\|_{L^p}^p\Bigr)^{\frac2p}\\
&\le C\,K^{-\frac2{n+1}}\,\bigl(h'_{B'}\bigr)^{\frac2{n+1}}\,\|w_{B'}u'_\tau\|_{L^p}^2 ,
\end{split}
\end{equation}
because the substitution \(z'=\Psi_\tau z\) gives the factor \(K^{\frac{2(n+2)}p-n}=K^{-\frac2{n+1}}\).

Let \(R'=K^{-2}R\). The numbers \(h'\) are admissible for \(R'\). If a tube in \(\cT(r,s)\) has the direction \(v'\), then \(\Psi_\tau^{-1}\) maps it to a tube in \(\cT(Kr,K^2s)\) with the direction \(\xi_\tau+K^{-1}v'\in[0,1]^n\). Therefore \(h'_{r,s}\le C\,h_{Kr,K^2s}\) for \(K^2\le r\le s\). We use this in \(D_{R'}(h')\). For \(R\ge K^6\) we have \(\sqrt{R'}\ge K^2\), and \(K\sqrt{R'}=\sqrt R\). So the term with the number \(m\) in \(D_{R'}(h')\) is at most
\begin{multline*}
C\,K^{-m(n+2)}\;h_{K^{m+3},K^{2m+4}}\,\min\Bigl\{\bigl(h_{\sqrt R,R}\bigr)^{n+1},\\
h_{K^{-m-1}R,R}\,\bigl(h_{\sqrt R,K^{m+1}\sqrt R}\bigr)^n,\ \bigl(h_{K^{m+3},K^{2m+4}}\bigr)^{\frac n2}\bigl(h_{K^{-m-1}R,R}\bigr)^{\frac{n+2}2}\Bigr\} .
\end{multline*}
This is \(CK^{n+2}\) times the term with the number \(m+1\) in \(D_R(h)\), and \(K^{m+1}\le K\sqrt{R'}=\sqrt R\). So
\begin{equation}\label{eq:weightscale}
D_{R'}(h')\le C\,K^{n+2}\,D_R(h) .
\end{equation}
By \eqref{eq:narrow}, \eqref{eq:rescaling} and the definition of \(A(R')\) the narrow cubes contribute to the left side of \eqref{eq:cubes} at most
\[
C_\eta\,K^\eta\,K^{-\frac2{n+1}}A(R')\,\bigl(K^{n+2}D_R(h)\bigr)^{\frac2{(n+1)(n+2)}}\sum_\tau\|f_\tau\|_{L^2}^2 .
\]
The powers of \(K\) except \(K^\eta\) cancel, and the last sum is \(\|f\|_{L^2}^2\). This is the second term in \eqref{eq:recursion}.

\subsection{Broad cubes}

It remains to show that the broad cubes contribute at most \(C_{K,\eps'}R^{\eps'}\) times the right side of \eqref{eq:cubes} without \(A(R)\). We only need the term with \(m=0\) in \(D_R(h)\). Let \(H_0\) be the function that is \(h_B^{2/(n+1)}\) in the ball \(|z-z_B|\le1\) for every \(B\in\cB\), and \(0\) elsewhere. It vanishes for \(t\notin[-R,2R]\). These balls lie in the cubes \(B\). So for every set \(E\)
\begin{equation}\label{eq:hzero}
\int_EH_0^{\frac{n+2}2}\,dz\le C\sum_{B\cap E\ne\emptyset}h_B^{\frac{n+2}{n+1}}\le C\,\bigl(\max_Bh_B\bigr)^{\frac1{n+1}}\sum_{B\cap E\ne\emptyset}h_B .
\end{equation}

\emph{The first term in the minimum.} Let \(N'=n+2\), and let the exponent \(N\) in \(w_B\) be large in comparison with \(n\). For all \(B\in\cB\)
\[
\|w_Bu\|_{L^p}^2\le C_K\int|u(z)|^2\,(1+|z-z_B|)^{-N'}\,dz\le C'_K\int(1+|y|)^{-N'}\int_{|z-z_B|\le1}|u(z+y)|^2\,dz\,dy .
\]
We multiply by \(h_B^{2/(n+1)}\) and add over \(B\). For fixed \(y\) the function \(u(z+y)\) is again a solution, whose norm is \(\|f\|_{L^2}\). So by Proposition~\ref{prop:products}(a) and \eqref{eq:hzero} for tubes \(E\)
\[
\sum_Bh_B^{\frac2{n+1}}\,\|w_Bu\|_{L^p}^2\le C_{K,\eps'}\,R^{\eps'}\Bigl(\max_Bh_B\,\bigl(h_{\sqrt R,R}\bigr)^{n+1}\Bigr)^{\frac2{(n+1)(n+2)}}\,\|f\|_{L^2}^2 .
\]

\emph{The second term in the minimum.} Let \(B\) be a broad cube, and let \(\tau_1,\dots,\tau_{n+1}\) be as in (i). Then \(\|w_Bu\|_{L^p}\le2K^n\|w_Bu_{\tau_i}\|_{L^p}\) for all \(i\). Since \(u_{\tau_i}\) has a bounded spectrum, we have for every exponent \(r>0\) (for \(r<1\) this is an inequality of Plancherel and P\'olya)
\[
\|w_Bu_{\tau_i}\|_{L^p}^r\le C_{K,r}\int|u_{\tau_i}(z+y)|^r\,(1+|y|)^{-N'}\,dy\qquad(|z-z_B|\le1) .
\]
We use this for \(r=\frac2{n+1}\), multiply the inequalities for \(i=1,\dots,n+1\), and integrate over the ball \(|z-z_B|\le1\). We consider all \(B\) with the same \(\tau_1,\dots,\tau_{n+1}\). For these \(B\) the sum of \(h_B^{2/(n+1)}\|w_Bu\|_{L^p}^2\) is at most
\[
C_K\int\!\cdots\!\int\prod_{i=1}^{n+1}(1+|y_i|)^{-N'}\Bigl[\int\prod_{i=1}^{n+1}|u_{\tau_i}(z+y_i)|^{\frac2{n+1}}\,H_0(z)\,dz\Bigr]dy_1\cdots dy_{n+1} .
\]
For the integral in the brackets we use Proposition~\ref{prop:products}(b) with \(\vartheta=2^nK^{-n}\). By \eqref{eq:hzero} for the cubes \(q\subset B_0\)
\[
\sum_{q\subset B_0}\Bigl(\int_qH_0^{\frac{n+2}2}\,dz\Bigr)^{n+1}\le C\,\max_Bh_B\,\sum_{q\subset B_0}\Bigl(\sum_{B\cap q\ne\emptyset}h_B\Bigr)^{n+1}\le C'\,\max_Bh_B\;h_{R,R}\,\bigl(h_{\sqrt R,\sqrt R}\bigr)^n .
\]
The number of the choices of \(\tau_1,\dots,\tau_{n+1}\) depends only on \(K\) and \(n\).

\emph{The third term in the minimum.} Here we use Proposition~\ref{prop:products}(c) instead of (b), and
\[
\int_{B_0}H_0^{n+1}\,dz\le C\sum_{B\cap B_0\ne\emptyset}h_B^2\le C'\,\max_Bh_B\;h_{R,R} .
\]
So the broad cubes contribute at most \(C_{K,\eps'}R^{\eps'}\bigl(\max_Bh_B\,h_{R,R}\bigr)^{1/(n+1)}\,\|f\|_{L^2}^2\), and \(\frac1{n+1}\) is the product of \(\frac{n+2}2\) and \(\frac2{(n+1)(n+2)}\).

Since \(\max_Bh_B\le h_{K^2,K^2}\), the three estimates together show that the broad cubes contribute at most \(C_{K,\eps'}R^{\eps'}D_R(h)^{\frac2{(n+1)(n+2)}}\|f\|_{L^2}^2\). This proves \eqref{eq:recursion} and Theorem~\ref{thm:tubes}. \qed

\begin{proof}[Proof of Corollary~\ref{cor:duzhang}]
A tube in \(\cT(r,s)\) is contained in \(C\frac sr\) balls with the radius \(r\). So \(H_{\lambda,\lambda^2}\le C\lambda\,b(\lambda)\), \(H_{R/\lambda,R}\le C\lambda\,b(R/\lambda)\) and \(H_{\sqrt R,\lambda\sqrt R}\le C\lambda\,b(\sqrt R)\). With the second term in the minimum
\[
\Lambda(\lambda)\le C\,\lambda^{-(n+2)+1+1+n}\,b(\lambda)\,b(R/\lambda)\,b(\sqrt R)^n\le C\,\Gamma\,b(\sqrt R)^n .
\]
This is the first inequality, and the second one follows from \(b(\sqrt R)^2\le\Gamma\).
\end{proof}

\subsection{Functions with the spectrum near a subspace}\label{sec:concentrated}

Let \(1\le k<n\), and let \(\hat f=0\) outside of the set of all \(\xi=(\xi',\xi'')\in[0,1]^k\times\RR^{n-k}\) with \(|\xi''|\le R^{-1/2}\). For a cube \(q''\subset\RR^{n-k}\) with the side length \(\sqrt R\) let
\[
H_{q''}(x',t)=R^{-\frac{n-k}2}\int_{q''}H(x',x'',t)\,dx''\qquad\bigl((x',t)\in\RR^k\times\RR\bigr) .
\]
Again \(0\le H_{q''}\le1\).

\begin{corollary}\label{cor:concentrated}
Let \(\mathcal A(H_{q''})\) be the factor of \(\|f\|_{L^2}^2\) on the right side of \eqref{eq:tubeestimate} for the weight \(H_{q''}\) in \(\RR^{k+1}\). Then
\[
\int|e^{it\Delta}f|^2\,H\,dx\,dt\le C\,\sup_{q''}\mathcal A(H_{q''})\,\|f\|_{L^2}^2 .
\]
Let \(b(r)\) be as in Corollary~\ref{cor:duzhang}, and \(\Gamma_k\) the supremum of \(r^{-(n-k)}\,b(r)\,b(R/r)\) for \(1\le r\le\sqrt R\). Then
\[
\int|e^{it\Delta}f|^2\,H\,dx\,dt\le C_\eps\,R^\eps\,\bigl(\Gamma_k\,b(\sqrt R)^k\,R^{-\frac{(n-k)(k+1)}2}\bigr)^{\frac2{(k+1)(k+2)}}\,\|f\|_{L^2}^2 .
\]
\end{corollary}

If \(b(r)\le\gamma_1r^\alpha\) for \(r\le\sqrt R\) and \(b(r)\le\gamma_2r^\beta\) for \(r\ge\sqrt R\), with \(\alpha-(n-k)\le\beta\), then \(\Gamma_k\le\gamma_1\gamma_2R^\beta\). So the second inequality contains \cite[Theorem~1.1]{Kim26} for the paraboloid, with \(m=k+1\) and \(d=n+1\) in the notation there.

\begin{proof}
Let \(c\) be the centre of \(q''\), and let \(f_y(x')=f(x',y)\) for \(y\in\RR^{n-k}\). For \(x''\in q''\) and \(0\le t\le R\) the function \(e^{i\ang{x''-c,\xi''}-it|\xi''|^2}\) of \(\xi''=R^{-1/2}\zeta\) and its derivatives with respect to \(\zeta\) are bounded for \(|\zeta|\le2\). We multiply it by a cutoff function and expand it in a Fourier series on the cube \(|\zeta_i|\le2\). This gives numbers \(a_l(x'',t)\) with \(|a_l|\le C(1+|l|)^{-N}\) and points \(y_l=c+\frac\pi2\sqrt R\,l\), \(l\in\ZZ^{n-k}\), such that
\[
e^{it\Delta}f(x',x'',t)=\sum_la_l(x'',t)\,e^{it\Delta}f_{y_l}(x',t) ,
\]
where on the right side \(\Delta\) is the Laplacian on \(\RR^k\). By the inequality of Cauchy and Schwarz and Theorem~\ref{thm:tubes} in \(\RR^{k+1}\)
\[
\int_{q''}\!\iint|e^{it\Delta}f|^2\,H\,dx'\,dt\,dx''\le C\,R^{\frac{n-k}2}\,\mathcal A(H_{q''})\sum_l(1+|l|)^{-N}\,\|f_{y_l}\|_{L^2(\RR^k)}^2 .
\]
We add over the cubes \(q''\) of a lattice. The sum of \(R^{\frac{n-k}2}\|f_y\|_{L^2}^2\) over the points \(y\) of a lattice with distances comparable to \(\sqrt R\) is at most \(C\,\|f\|_{L^2}^2\), because the spectrum of \(f\) with respect to \(x''\) is contained in the ball \(|\xi''|\le R^{-1/2}\). This proves the first inequality.

For the second one let \(b''(r)\) be the supremum of the integrals of \(H_{q''}\) over the balls in \(\RR^{k+1}\) with the radius \(r\). For \(r\le\sqrt R\) the product of such a ball and \(q''\) is contained in \(C(\sqrt R/r)^{n-k}\) balls with the radius \(r\) in \(\RR^{n+1}\), and for \(\sqrt R\le r\le R\) in \(C\) balls with the radius \(r\). So \(b''(r)\le C\,r^{-(n-k)}\,b(r)\) for \(r\le\sqrt R\) and \(b''(r)\le C\,R^{-(n-k)/2}\,b(r)\) for \(r\ge\sqrt R\). We use Corollary~\ref{cor:duzhang} in \(\RR^{k+1}\).
\end{proof}

\section{How much is lost}\label{sec:loss}

We consider the parabola \(\{(\xi,\xi^2)\}\) and \(p=6\). In \eqref{eq:main} the factor \(\delta^{-\eps}\) cannot be replaced by anything smaller than \(c\log\frac1\delta\). This is Bourgain's example \cite{Bou93} for decoupling, the sum of the functions \(e^{i(kx+k^2t)}\) with \(0\le k<\frac1\delta\), after a dilation and multiplied by a function that decreases slowly. Here all local masses are comparable, so that nothing is gained by the weights.

In the other direction the proof shows how the loss depends on the best constant \(D(\delta)\) in \eqref{eq:decoupling}. The sets \(|z|_\theta\le1\) contain balls with the radius \(\frac c\delta\). So the number \(\rho\) is not needed as long as the cubes \(B\) are smaller than these balls, and in the first step we can choose \(2^{-k}\) comparable to \(\delta^{1/2}\). After this step \(\delta\) is replaced by a number comparable to \(\delta^{1/2}\), and we continue in the same way. So the factor is at most the product of the numbers \(C\,D(\delta_i)^6\) with \(\delta_i=C\delta^{1/2^i}\) and \(1\le i\le C\log\log\frac1\delta\). Guth, Maldague and Wang \cite{GMW24} proved that \(D(\delta)\le C(\log\frac1\delta)^C\), and Du \cite{Du26} that \(\frac16\) is the smallest exponent of the logarithm. Therefore \(\delta^{-\eps}\) can be replaced by \(\exp\bigl(C(\log\log\frac1\delta)^2\bigr)\) for small \(\delta\). The same is true for the paraboloid in \(\RR^3\) and \(p=4\). There the best constant in \eqref{eq:decoupling} is at most \(C(\log\frac1\delta)^{1/4}\) by theorems of Lai and Xu \cite{LaXu26} and of Oliveira and Ramos \cite{OlRa26}, and this is the right order. We do not know whether in these two cases \(C\log\frac1\delta\) is enough.


\begin{thebibliography}{99}\small
\setlength{\itemsep}{0pt plus 1pt}
\bibitem{BCT06} J.~Bennett, A.~Carbery and T.~Tao, \emph{On the multilinear restriction and Kakeya conjectures}, Acta Math. 196 (2006), 261--302.
\bibitem{Bou93} J.~Bourgain, \emph{Fourier transform restriction phenomena for certain lattice subsets and applications to nonlinear evolution equations. I. Schr\"odinger equations}, Geom. Funct. Anal. 3 (1993), 107--156.
\bibitem{BoDe15} J.~Bourgain and C.~Demeter, \emph{The proof of the \(l^2\) decoupling conjecture}, Ann. of Math. 182 (2015), 351--389, arXiv:1403.5335.
\bibitem{BDG16} J.~Bourgain, C.~Demeter and L.~Guth, \emph{Proof of the main conjecture in Vinogradov's mean value theorem for degrees higher than three}, Ann. of Math. (2) 184 (2016), 633--682.
\bibitem{CaSe00} A.~Carbery and A.~Seeger, \emph{Weighted inequalities for Bochner--Riesz means in the plane}, Q. J. Math. 51 (2000), 155--167.
\bibitem{CIW24} A.~Carbery, M.~Iliopoulou and H.~Wang, \emph{Some sharp inequalities of Mizohata--Takeuchi-type}, Rev. Mat. Iberoam. 40 (2024), 1387--1418, arXiv:2302.11877.
\bibitem{CLPY26} A.~Carbery, Z.~K. Li, Y.~Pang and P.-L. Yung, \emph{A weighted formulation of refined decoupling and inequalities of Mizohata--Takeuchi-type for the moment curve}, J. Geom. Anal. 36 (2026), Article 48, arXiv:2510.04345.
\bibitem{Dem20} C.~Demeter, \emph{On the refined Strichartz estimates}, arXiv:2002.09525 (2020).
\bibitem{DGW20} C.~Demeter, L.~Guth and H.~Wang, \emph{Small cap decouplings}, Geom. Funct. Anal. 30 (2020), 989--1062.
\bibitem{Du26} J.~Du, \emph{The sharp logarithmic loss in parabola decoupling}, arXiv:2612.33886 (2026).
\bibitem{DGL17} X.~Du, L.~Guth and X.~Li, \emph{A sharp Schr\"odinger maximal estimate in \(\mathbb R^2\)}, Ann. of Math. (2) 186 (2017), 607--640.
\bibitem{DGLZ18} X.~Du, L.~Guth, X.~Li and R.~Zhang, \emph{Pointwise convergence of Schr\"odinger solutions and multilinear refined Strichartz estimates}, Forum Math. Sigma 6 (2018), e14.
\bibitem{DHL26} X.~Du, T.~L.~J. Harris and J.~Li, \emph{The divergence set for the wave equation in higher dimensions}, arXiv:2609.19691 (2026).
\bibitem{DORZ23} X.~Du, Y.~Ou, K.~Ren and R.~Zhang, \emph{Weighted refined decoupling estimates and application to Falconer distance set problem}, arXiv:2309.04501 (2023).
\bibitem{DuZh19} X.~Du and R.~Zhang, \emph{Sharp \(L^2\) estimates of the Schr\"odinger maximal function in higher dimensions}, Ann. of Math. (2) 189 (2019), 837--861, arXiv:1805.02775.
\bibitem{GGGHMW26} S.~Gan, S.~Guo, L.~Guth, T.~L.~J. Harris, D.~Maldague and H.~Wang, \emph{On restricted projections to planes in \(\mathbb R^3\)}, Amer. J. Math. 148 (2026), 915--960, arXiv:2207.13844.
\bibitem{GLYZ21} S.~Guo, Z.~K. Li, P.-L. Yung and P.~Zorin-Kranich, \emph{A short proof of \(\ell^2\) decoupling for the moment curve}, Amer. J. Math. 143 (2021), 1983--1998.
\bibitem{GOZZ23} S.~Guo, C.~Oh, R.~Zhang and P.~Zorin-Kranich, \emph{Decoupling inequalities for quadratic forms}, Duke Math. J. 172 (2023), 387--445.
\bibitem{Gut10} L.~Guth, \emph{The endpoint case of the Bennett--Carbery--Tao multilinear Kakeya conjecture}, Acta Math. 205 (2010), 263--286.
\bibitem{GIOW20} L.~Guth, A.~Iosevich, Y.~Ou and H.~Wang, \emph{On Falconer's distance set problem in the plane}, Invent. Math. 219 (2020), 779--830.
\bibitem{GMW24} L.~Guth, D.~Maldague and H.~Wang, \emph{Improved decoupling for the parabola}, J. Eur. Math. Soc. 26 (2024), 875--917.
\bibitem{Har18} T.~L.~J. Harris, \emph{Refined Strichartz inequalities for the wave equation}, arXiv:1805.07146 (2018).
\bibitem{Kim26} J.~Kim, \emph{Weighted decoupling with lower-dimensional frequency localization}, arXiv:2605.02246 (2026).
\bibitem{KiKo25} J.~Kim and H.~Ko, \emph{Weighted wave envelope estimates for the parabola}, arXiv:2511.04503 (2025).
\bibitem{LaXu26} X.~Lai and S.~Xu, \emph{Sharp endpoint decoupling for the paraboloid in three dimensions}, arXiv:2612.26385 (2026).
\bibitem{OlRa26} I.~Oliveira and J.~Ramos, \emph{An elementary proof of sharp \(\ell^2\) decoupling for the paraboloid in \(\mathbb R^3\)}, arXiv:2612.38022 (2026).
\bibitem{OAI26} OpenAI, \emph{Endpoint pointwise convergence for the Schr\"odinger equation in higher dimensions}, preprint, 24 September 2026, \url{https://github.com/openai/math/blob/main/preprints/Endpoint-pointwise-convergence-for-the-Schrodinger-equation-in-higher-dimensions-September-24-2026/paper.pdf}.
\bibitem{Ort26} A.~Ortiz, \emph{A sharp weighted Fourier extension estimate for the cone in \(\mathbb R^3\) based on circle tangencies}, J. Anal. Math. 159 (2026), 747--800, arXiv:2307.11731.
\bibitem{PrSe07} M.~Pramanik and A.~Seeger, \emph{\(L^p\) regularity of averages over curves and bounds for associated maximal operators}, Amer. J. Math. 129 (2007), 61--103.
\bibitem{SiPa26} S.~Singh and V.~P. Singh Parmar, \emph{Repairing the refined-decoupling proof of the \(5/4\) planar pinned Falconer theorem}, arXiv:2608.28711 (2026).
\end{thebibliography}
\end{document}